\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
  urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\numberwithin{equation}{section}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\vp}{v_p}
\newcommand{\ct}[2]{[ #1^{#2} ]\,}
\newcommand{\eps}{\varepsilon}

\newcommand{\HH}{\mathcal H}
\newcommand{\DD}{\mathcal D}

\allowdisplaybreaks[1]
\title[Reflection and prime powers for binomial squares]{Reflection modulo the cube of a prime and prime-power truncations of central binomial squares}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher}
\makeatletter
\let\setresearchauthors\@setauthors
\renewcommand{\@setauthors}{\setresearchauthors
  \par\nobreak\vskip-2pt\centerline{\normalfont\small\itshape Research Manuscript}\nobreak\vskip1pt}
\makeatother
\date{December 26, 2026}
\hypersetup{pdftitle={Reflection modulo the cube of a prime and prime-power truncations of central binomial squares},pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c}}
\begin{document}
\begin{abstract}
For primes $p\equiv3\pmod4$, we prove that the length-$p$ sums of central
binomial squares at bases $-16$ and $8$ are negatives of each other
modulo $p^3$. The third digit is obtained from a polynomial Wronskian
and a finite logarithm identity. At bases $-16$, $8$ and $32$ we give
a valuation bound for every aligned block and evaluate the truncations
of length $p^{2n}$ modulo $p^{n+2}$ for every positive $n$.
Together with an inverse-square telescoping formula and a consequence of
two earlier Catalan evaluations of Z.-H. Sun, these arguments address the
four parts of Z.-W. Sun's 2019 Conjecture~15.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}
The same three arguments of a Legendre polynomial arise from three
different geometric weights on central binomial squares. At primes
$p\equiv3\pmod4$, parity accounts for the first cancellation.
It does not by itself explain why two length-$p$ sums cancel
to three digits, or why a truncation at an even power of $p$
has a prescribed leading term independent of the choice of weight.

These questions occur in Z.-W. Sun's list of one hundred conjectures
\cite[Conjecture~15, pp.~13--14]{sun19}. The reflection congruence
appeared earlier in \cite[Conjecture~5.5, last display]{sun11}.
The point of the argument below is to isolate the coefficient of $p^2$
in the reflection defect and compute its value at a simple root.
For the even powers we use a separate estimate on blocks and an
explicit calculation of the contribution of translation to a
Legendre coefficient. The base set and the square of the binomial
coefficient are important here. In particular, the block laws
for weighted central binomial \emph{cubes} in
\cite[Theorems A and F]{blocks} concern different sums.

\subsection*{Notation and main results}
Let $p$ be an odd prime, $h=(p-1)/2$, $q=(2^{p-1}-1)/p$ and
$\eps=(\frac2p)$, with the Legendre symbol convention. Set
\[
 B_k=\binom{2k}k,\qquad C_k=\frac{B_k}{k+1},\qquad
 c_k(m)=\frac{B_k^2}{m^k},\qquad
 S_N(m)=\sum_{k=0}^{N-1}c_k(m)\quad (p\nmid m).
\]
We normalize $\vp(p)=1$ and $\vp(0)=+\infty$. Congruences of rational
numbers are interpreted in the $p$-adic field after cancellation.
A coefficient of a polynomial in $t$ is denoted by $\ct tj$.

\begin{introtheorem}[Reflection]\label{mainref}
For every prime $p\equiv3\pmod4$,
\[
 S_p(-16)+S_p(8)\equiv0\pmod{p^3}.
\]
\end{introtheorem}
The proof in Section~\ref{secref} also evaluates the reflection defect
at every zero of the reduced Legendre polynomial.

\begin{introtheorem}[Blocks and even powers]\label{mainblocks}
Let $p\equiv3\pmod4$ be prime and $m\in\{-16,8,32\}$.
For all integers $a,b\ge0$ and $N,n\ge1$,
\begin{align*}
 \vp\left(\sum_{k=ap^b}^{(a+1)p^b-1}c_k(m)\right)
 &\ge 2\vp(B_a)+\lceil b/2\rceil,\\
 \vp(S_N(m))&\ge\lceil \vp(N)/2\rceil,\\
 S_{p^{2n}}(m)&\equiv(-p)^n\pmod{p^{n+2}}.
\end{align*}
\end{introtheorem}
Sections~\ref{secblocks}--\ref{sectrans} prove Theorem~\ref{mainblocks}.
The inequality in \cite[p.~13, Conjecture~15(iii)]{sun19} is non-strict, with lower bound
$\lfloor(\vp(N)+1)/2\rfloor$. Equality holds at $N=1$ and at every
$N=p^{2n}$, so a strict version would be false.

\begin{introtheorem}[Inverse squares]\label{maininv}
For every odd prime $p$,
\[
 \sum_{k=1}^{h}\frac{(2k^2-4k+1)8^k}{k^2 B_k^2}
 \equiv 2-2\eps+5\eps p q\pmod{p^2}.
\]
\end{introtheorem}
The proof in Section~\ref{sechalf} starts from an identity at every
finite cutoff.

\begin{introcorollary}[Weighted Catalan cubes]\label{maincat}
For every prime $p\equiv1\pmod3$,
\[
 \sum_{k=0}^{h}\frac{kC_k^3}{16^k}\equiv2p-2\pmod{p^2}.
\]
\end{introcorollary}
This last assertion follows by subtraction from Z.-H. Sun
\cite[Theorem~4.3]{zhsun}. Y.~Liu \cite[Corollary~3.1]{liu}
gives a refinement modulo $p^3$. Section~\ref{sechalf} explains
the deduction and the precise scope of this earlier work.
In the order of \cite[Conjecture~15]{sun19}, the four assertions
correspond to Theorems~\ref{maininv}, \ref{mainref}, \ref{mainblocks}
and Corollary~\ref{maincat}. We make no claim of priority for these statements.

\section{Proof strategy and dependencies}
The two branches involving squares share polynomial identities.
For reflection we first pass to a polynomial over $\Fp$. A
Wronskian makes the value of the error accessible even though the
leading term vanishes at the point of evaluation. For long blocks,
valuation gain every second digit bounds the tails in a finite
deformation. The last two digits must then be recovered from the
central coefficient and the effect of translation. The two half
sums can be evaluated separately.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,
 instep/.style={draw,thin,rounded corners=1.5pt,align=center,inner sep=4pt,font=\small},
 main/.style={instep,thick,fill=gray!10},ext/.style={instep,dashed,draw=citeblue},
 arr/.style={-{Stealth[length=2mm]},thin}]
\node[instep] (p) at (0,0) {Lemma~\ref{legpoly}\\Legendre identities};
\node[instep] (l) at (-4.6,-1.55) {Lemma~\ref{logid}\\weighted logarithms};
\node[instep] (w) at (0,-1.55) {Proposition~\ref{defect}\\reflection defect};
\node[instep] (b) at (4.6,-1.55) {Lemma~\ref{blockest}\\aligned blocks};
\node[main] (a) at (-2.2,-3.1) {Theorem~\ref{mainref}\\reflection};
\node[instep] (de) at (2.4,-3.1) {Lemma~\ref{deform}\\tail estimate};
\node[instep] (ce) at (-1.9,-4.7) {Lemma~\ref{central}\\central coefficient};
\node[instep] (tr) at (2.4,-4.7) {Lemma~\ref{translate}\\translation};
\node[main] (r) at (4.6,-6.35) {Theorem~\ref{mainblocks}\\all lengths};
\draw[arr] (p)--(w);
\draw[arr] (p)--(b);
\draw[arr] (w)--(a);
\draw[arr] (l)--(a);
\draw[arr] (p.south east)--(de.north);
\draw[arr] (p.south west)--(-2.2,-1.55)--(a.north);
\draw[arr] (b)--(de);
\draw[arr] (ce)--(tr);
\draw[arr] (ce.south)--++(0,-1.65)--(r.west);
\draw[arr] (de.east)--++(.65,0)|-([yshift=4mm]r.north)--(r.north);
\draw[arr] (tr)--(r);
\draw[arr] (b.east)--++(.4,0)|-(r.east);
\node[instep] (h) at (-4.6,-6.4) {Lemma~\ref{harm}\\harmonic sums};
\node[main] (i) at (-4.6,-8) {Theorem~\ref{maininv}\\inverse squares};
\node[ext] (e) at (.25,-8) {Z.-H. Sun \cite[Thm.~4.3]{zhsun}};
\node[main] (d) at (4.6,-8) {Corollary~\ref{maincat}\\Catalan cubes};
\draw[arr] (h)--(i);
\draw[arr] (h)--(ce);
\draw[arr] (h.west)--++(-.3,0)|-(a.west);
\draw[arr] (e)--(d);
\end{tikzpicture}
\end{center}
Thin boxes denote intermediate results, bold boxes the four conclusions,
and the dashed blue box an external theorem. Arrows run from inputs to
consequences. Lemma~\ref{central} also supplies the central value used to
finish Theorem~\ref{mainblocks}; its use in Lemma~\ref{translate}
is through a ratio of factorials. No numerical test is an input.

\section{Preliminaries}\label{prelim}
Let $H_j=\sum_{i=1}^j1/i$, with $H_0=0$. Two elementary harmonic
evaluations will distinguish the correction to the central coefficient
from that due to translation.

\begin{lemma}\label{harm}
For every odd prime $p$,
\[
 H_h\equiv-2q,\qquad H_{\lfloor h/2\rfloor}\equiv-3q\pmod p .
\]
\end{lemma}
\begin{proof}
For $1\le j<p$, expanding $\binom pj/p$ modulo $p$ gives
$(-1)^{j-1}/j$. Thus $(2^p-2)/p\equiv H_{p-1}-H_h$.
Pairing $i$ with $p-i$ gives $H_{p-1}\equiv0$. Write $s=\lfloor h/2\rfloor$.
The odd indices up to $h$ are paired with the even indices above $h$,
so $H_h-H_s/2\equiv-(H_h-H_s)/2$. This gives both formulas.
\end{proof}

For $j\ge0$ let $P_j$ denote the Legendre polynomial defined by
$P_j(1-2X)=(d/dX)^j(X^j(1-X)^j)/j!$. In particular
$P_j(-u)=(-1)^jP_j(u)$ by reflection.

\begin{lemma}\label{legpoly}
For $j\ge0$ and $M=2j+1$ one has
\begin{align}
 P_j(1-2X)&=\sum_{k=0}^j\frac{B_k^2 X^k}{16^k}
          \prod_{i=1}^k\left(1-\frac{M^2}{(2i-1)^2}\right),\label{legeq}\\
 P_j(1+2x)&=\ct tj (1+t)^j(1+x+xt)^j.\label{legcoef}
\end{align}
For $j=h$, the reduction of $P_h(1-2X)$ modulo $p$ is
$P(X)=\sum_{k=0}^h\binom hk^2 X^k$. When $h$ is odd,
\[
 P(-1)=P(2)=P(1/2)=0 \quad\text{in }\Fp.
\]
\end{lemma}
\begin{proof}
The definition gives coefficient $(-1)^k\binom jk\binom{j+k}k$
at $X^k$. Its consecutive ratio is $((2k-1)^2-M^2)/(4k^2)$,
which proves \eqref{legeq}. The coefficient of $x^k$ in
\eqref{legcoef} is $\binom jk\ct tj(1+t)^{j+k}$, as required.
For $j=h$ use $\binom{h+k}k\equiv(-1)^k\binom hk$ for $0\le k\le h$.
If $h$ is odd, the palindromic coefficients give $P(-1)=0$,
and $P(1-X)=-P(X)$ gives the other two roots.
\end{proof}

\section{The third digit of the reflection law}\label{secref}
Throughout this section let $p\equiv3\pmod4$. Over $\Fp$ define
\[
 L(X)=\sum_{j=1}^h\binom hj^2\frac{X^j}{j},\qquad
 Q(X)=\sum_{j=1}^h\frac{X^j}{j},\qquad
 \ell(X)=\sum_{j=1}^{p-1}\frac{X^j}{j}.
\]
The combination $2L(2)-L(-1)$ will appear because reflection
interchanges $-1$ and $2$. The next proof of its value actually
works for every odd prime.

\begin{lemma}\label{logid}
In $\Fp$ one has
\[
 L(1)=-2H_h,\qquad 2L(2)-L(-1)=-H_h .
\]
\end{lemma}
\begin{proof}
The polynomial $\sum_{j=1}^h\binom hj Y^j/j$ equals
$Q(1+Y)-H_h$. Both have constant term zero and derivative
$((1+Y)^h-1)/Y$, and their degrees are less than $p$. Therefore
\[
 L(x)+H_h=\ct th(1+t)^hQ(1+xt).
\]
At $x=1$ the right side is
$\sum_{j=1}^h\binom{h+j}j/j=\sum_{j=1}^h(-1)^j\binom hj/j=-H_h$,
using the polynomial at $Y=-1$. For $x=2$, multiply by $t^h$ and
extract degree $2h=p-1$. Translation preserves this coefficient
for polynomials of degree at most $3h$ since $\binom d{p-1}$ is divisible
by $p$ for $p\le d\le3h$. Indeed the numerator contains $p$ whereas
$(p-1)!$ does not. Rescaling by $2$ also preserves the coefficient.
With $y=1+2t$ and $4^h=1$ in the field this gives
\[
 L(2)+H_h=\ct y{2h}(y^2-1)^h Q(y)
          =\frac12\sum_{a=1}^{\lfloor h/2\rfloor}
                    \frac{(-1)^a}{a}\binom ha .
\]
It remains to prove the following identity over $\mathbb Q$ for every
$n\ge0$,
\begin{equation}\label{finiteid}
 \sum_{j=1}^n\frac{(-1)^j}{j}\binom nj^2+H_n
 =\sum_{a=1}^{\lfloor n/2\rfloor}\frac{(-1)^a}{a}\binom na .
\end{equation}
Both sides vanish for $n=0$. For $n\ge1$ put $a=\lfloor n/2\rfloor$,
and let $U_n,V_n$ be the sums of $(-1)^j\binom nj^2$ and
$j(-1)^j\binom nj^2$ over $0\le j\le n$. From
$\binom{n-1}j=(1-j/n)\binom nj$ the increment of the left side is
$(2nU_n-V_n-n)/n^2$. Multiplying binomial polynomials gives
\[
 U_n=\ct tn(1-t^2)^n,\qquad
 V_n=-n\ct t{n-1}(1+t)(1-t^2)^{n-1}.
\]
For $n=2a$ these are $2(-1)^a\binom{n-1}a$ and
$n(-1)^a\binom{n-1}a$. For $n=2a+1$ they are $0$ and
$-n(-1)^a\binom{n-1}a$. The increment is thus
\[
 \frac{(1+2\mathbf 1_{2\mid n})(-1)^a\binom{n-1}a-1}{n}.
\]
On the right use Pascal's rule to get
$\sum_{j=1}^a(-1)^j\binom nj/n$, plus
$(-1)^a\binom{n-1}a/a$ for even $n$ since the upper limit
increases. The alternating sum through $a$ including index zero
is $(-1)^a\binom{n-1}a$, by another application of Pascal's identity.
The increments agree. Apply \eqref{finiteid} with $n=h$ to obtain
$2(L(2)+H_h)=L(-1)+H_h$, as claimed.
\end{proof}

Let
\[
 F(X)=\sum_{k=0}^{p-1}\frac{B_k^2 X^k}{16^k},\qquad
 \HH(X)=\left(\frac{F(X)+F(1-X)}{p^2}\right)\bmod p.
\]
The quotient here is coefficientwise integral. Indeed
\eqref{legeq} shows that $F\equiv P_h(1-2X)\pmod{p^2}$, since
$2i-1$ is a unit for $i\le h$ and $p\mid B_k$ for $h<k<p$.
The polynomial $P_h$ is odd. In particular $\HH$ is symmetric
under reflection. We use $P$ as in Lemma~\ref{legpoly}.

\begin{proposition}\label{defect}
Every root $\alpha$ of $P$ over an algebraic closure of $\Fp$
is simple, lies outside $\{0,1\}$ and satisfies
\[
 4\alpha(1-\alpha)P'(\alpha)\HH(\alpha)
 =\alpha^p L(\alpha)+(1-\alpha)^p L(1-\alpha)-\ell(\alpha)-L(1).
\]
\end{proposition}
\begin{proof}
Set $\DD f=(X(1-X)f')'-f/4$. If $f=\sum f_j X^j$, the coefficient
of $X^j$ in $\DD f$ is $(j+1)^2 f_{j+1}-(j+1/2)^2 f_j$.
Consequently the one missing term at the endpoint gives
\[
 \DD F=-p^2\frac{B_p^2}{16^p}X^{p-1}.
\]
Since $B_p\equiv2\bmod p$ by the coefficient of $t^p$ in $(1+t)^{2p}$,
and $\DD$ commutes with reflection, we obtain
\[
 \DD P=0,\qquad
 \DD\HH=-\tfrac14(X^{p-1}+(1-X)^{p-1})
 \quad\text{in }\Fp[X].
\]
The values $P(0)=1$ and $P(1)=-1$ exclude the singular points. If
$\alpha$ had multiplicity $r$ with $2\le r\le h$, the term of
order $r-2$ in $\DD P$ would have coefficient
$\alpha(1-\alpha)r(r-1)$ times the first nonzero local coefficient
of $P$. This contradicts $\DD P=0$.

Define the weighted Wronskian $W=X(1-X)(P\HH'-\HH P')$.
Differentiation gives $W'=P\DD\HH-\HH\DD P$. We claim that
\begin{equation}\label{wronsk}
 -4W=X^pL(X)+(1-X)^pL(1-X)-\ell(X)-L(1).
\end{equation}
The derivatives agree, using $XL'(X)=P(X)-1$, $P(1-X)=-P(X)$ and
$\ell'(X)=(1-X)^{p-1}-X^{p-1}$ by the binomial expansion. The two
sides are symmetric, since $\ell(X)$ is the reduction of
$(1-X^p-(1-X)^p)/p$ and $P$ is antisymmetric. A polynomial with
zero derivative and degree below $2p$ is $c+dX^p$. Symmetry forces
$d=0$ and evaluation at zero forces $c=0$. This proves
\eqref{wronsk}. At $\alpha$ the factor $P$ vanishes, giving the
stated identity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{mainref}]
By Lemma~\ref{legpoly} we can take $\alpha=-1$. The integral
polynomial for $\ell$ gives $\ell(-1)=-2q=H_h$ in $\Fp$ by
Lemma~\ref{harm}. The right side of Proposition~\ref{defect} is
$-H_h-H_h+2H_h=0$ by Lemma~\ref{logid}. The coefficient multiplying
$\HH(-1)$ is nonzero, and $F(-1)+F(2)\equiv0\pmod{p^3}$ follows.
This proves Theorem~\ref{mainref}, including $p=3$.
\end{proof}

\section{Aligned blocks and deformation}\label{secblocks}
Assume for the next three sections that $p\equiv3\pmod4$ and
$m\in\{-16,8,32\}$. Write $z=16/m$, $c_k=c_k(m)$ and let $U(j)$
be the product of the positive integers through $j$ prime to $p$,
with $U(0)=1$. The estimate below accounts for all digits of the
starting index of a block.

\begin{lemma}\label{blockest}
For every $a,b\ge0$,
\[
 \sum_{ap^b\le k<(a+1)p^b}c_k\in c_a p^{\lceil b/2\rceil}\Zp.
\]
\end{lemma}
\begin{proof}
For $0\le d<p$, the quotient $W_d(a)=c_{pa+d}/c_a$ is the
square of
\[
 \frac{U(2pa)}{U(pa)^2}
 \frac{\prod_{i=1}^{2d}(2pa+i)}{\prod_{i=1}^d(pa+i)^2}
\]
times $m^{-(p-1)a-d}$. This follows by removing the multiples of $p$
from the three long factorials. The denominators displayed are
units. If $a$ increases by $p^t$, $t\ge0$, the numerator $U(2pa)$
gains two complete systems of units modulo $p^{t+1}$ and each
denominator $U(pa)$ gains one. The short products are unchanged
modulo $p^{t+1}$, even when a numerator factor is divisible by $p$.
Also $(m^{p-1})^{p^t}\equiv1\pmod{p^{t+1}}$ by Fermat's theorem
and repeated powering. Iteration gives
\[
 a\equiv a'\pmod{p^t}\ \Longrightarrow\
 W_d(a)\equiv W_d(a')\pmod{p^{t+1}}.
\]
The sum over $d$ at $a=0$ is $F(z)$ and vanishes modulo $p$
by Lemma~\ref{legpoly}.

Define $Tf(a)=\sum_{d=0}^{p-1} W_d(a)f(pa+d)$ for functions
from the nonnegative integers to $\Zp$. Call $f$ Lipschitz if
agreement modulo $p^t$ implies agreement of the outputs modulo $p^t$
for each $t\ge0$. Call it contracting if the outputs agree modulo
$p^{t+1}$. By the last display $T$ sends Lipschitz functions to
contracting ones. For a contracting $f$, the reduction of $f$ is
constant, so $Tf\equiv0\bmod p$ and $Tf/p$ is Lipschitz. Starting
with the contracting function $1$, induction gives
$T^b1\in p^{\lceil b/2\rceil}\Zp$ pointwise. The factors $W_d$
telescope over successive digits, so $c_aT^b1(a)$ is exactly the
asserted sum.
\end{proof}

In particular partitioning the first $N$ terms into blocks of length
$p^{\vp(N)}$ proves the two valuation assertions in
Theorem~\ref{mainblocks}. To pass to even powers put
\[
 r=2n,\quad N=p^r,\quad H_i^*=(p^i-1)/2,\quad
 H=H_r^*,\quad D_i=H_i^*/2\ \ (i\ \text{even}).
\]
The star distinguishes a half length from a harmonic number.

\begin{lemma}\label{deform}
For every $n\ge1$,
\[
 S_N(m)\equiv P_H(1-2z)\pmod{p^{n+2}}.
\]
\end{lemma}
\begin{proof}
In \eqref{legeq} take $M=N$. Put $\lambda_j=N^2/(2j-1)^2$
for $1\le j\le H+1$. The last factor $1-\lambda_{H+1}$ is zero,
so expanding $1-\prod(1-\lambda_j)$ from the left gives exactly
\[
 S_N(m)-P_H(1-2z)
 =\sum_{j=1}^{H+1}\lambda_j
    \prod_{i<j}(1-\lambda_i)\sum_{k=j}^{N-1} c_k .
\]
The product starts at $i=1$ and is integral. Put $b=\vp(2j-1)$.
If $b=0$, the prefactor has valuation $2r\ge n+2$. Otherwise $j$
has offset $(p^b+1)/2$ in its block of length $p^b$. The subsequent
complete blocks contribute valuation at least $\lceil b/2\rceil$
by Lemma~\ref{blockest}.

For the initial fragment, the last $b$ digits of $k$ in base $p$
form a string larger than $b$ copies of $h$. Partition this fragment
according to the first differing digit from the left and its value.
Each such prefix of length $u\ge1$ has $u-1$ copies of $h$ and then a digit
exceeding $h$. It leaves a complete block of length $p^{b-u}$.
On doubling the index of this smaller block there are at least $u$
carries, starting at its units digit. Indeed the first carry
propagates through the $u-1$ digits equal to $h$. The identity
\[
 \vp(B_a)=\sum_{i\ge1}\big(\lfloor2a/p^i\rfloor-2\lfloor a/p^i\rfloor\big)
\]
follows by counting multiples in factorials. Each summand records
one carry. Lemma~\ref{blockest} therefore gives valuation at least
$2u+\lceil(b-u)/2\rceil\ge2+\lceil(b-1)/2\rceil$.
If $b<r$ the total bound
$2(r-b)+\lceil b/2\rceil\ge n+2$ suffices. If $b=r$, then
$j=H+1$ and only the fragment occurs. Its bound is already $n+2$.
\end{proof}

\section{The central coefficient}\label{seccentral}
Put $A_i=\binom{H_i^*}{D_i}$ for even $i\ge0$, in particular $A_0=1$.
The constant term of $P_H$ is $(-1)^{D_r}A_r/2^H$ by Rodrigues'
formula, or by taking degree $H$ in $(1+t)^H(1-t)^H/2^H$ in
\eqref{legcoef}. Since $p^{2n}\equiv1\bmod 8$, $D_r$ is even.

\begin{lemma}\label{central}
For every $n\ge1$,
\[
 A_{2n}\equiv(-p)^n(1+pq/2)\pmod{p^{n+2}}.
\]
\end{lemma}
\begin{proof}
Write $p=4s+3$, $d=3s+2$. The factorial recursion
$j!=p^{\lfloor j/p\rfloor}\lfloor j/p\rfloor!U(j)$ applied twice gives
\begin{equation}\label{facratio}
 \frac{A_r}{pA_{r-2}}=
 \frac{U(H_r^*)U(H_{r-1}^*)}
 {U(D_r)^2 U(\lfloor D_r/p\rfloor)^2}.
\end{equation}
Indeed $\lfloor H_r^*/p\rfloor=H_{r-1}^*$ and
$\lfloor D_r/p\rfloor=(p^{r-1}-3)/4$, so the difference
of the first factorial exponents is $1$. The second floors are
$H_{r-2}^*$ and $D_{r-2}$, whose corresponding difference is zero.

First suppose $r\ge4$. Each interval of $p^2$ consecutive integers
has unit product $-1\bmod p^2$ by pairing inverses, since the only
self-inverse units are $1,-1$. Both numerator arguments in
\eqref{facratio} have remainder $H_2^*$ modulo $p^2$, with quotients
$H_{r-2}^*$ and $H_{r-3}^*$, respectively even and odd. The two
denominator remainders are $D_2$ and $3D_2$, since
$\lfloor D_r/p\rfloor-3D_2=p^2(p^{r-3}-3)/4$. Pairing units $j,p^2-j$
gives
\[
 U(H_2^*)^2\equiv1,\qquad
 \big(U(D_2)U(3D_2)\big)^2\equiv1\pmod{p^2}.
\]
For the first identity there are $p(p-1)/2$ units in the first half,
an odd count, and for the second use $D_2+3D_2=p^2-1$ and square
to remove the sign. Thus the ratio in \eqref{facratio} is $-1\bmod p^2$.

For $r=2$, expanding over complete blocks and the last incomplete
block gives, for $a\ge0$ and $0\le c<p$,
\[
 U(ap+c)\equiv (p-1)!^a c!\,(1+apH_c)\pmod{p^2}
\]
because $H_{p-1}\equiv0\bmod p$. With $H_2^*=hp+h$ and $D_2=sp+d$,
the ratio in \eqref{facratio} becomes
\[
 (p-1)!\left(\frac{h!}{d!\,s!}\right)^2
 \big(1+p(hH_h-2sH_d)\big)\pmod{p^2}.
\]
Let $R=(p-1)!$. Since $h$ is odd and $d+s=p-1$, pairing complementary
factors gives
\[
 R\equiv-(h!)^2(1-pH_h),\qquad
 d!\,s!\equiv(-1)^sR(1+pH_s)\pmod{p^2},\qquad H_d\equiv H_s\pmod p .
\]
The ratio is therefore
\[
 -\big(1+p((h+1)H_h-2(s+1)H_s)\big)
 \equiv-(1+pq/2)\pmod{p^2}
\]
by Lemma~\ref{harm}, since $h+1\equiv1/2$ and $s+1\equiv1/4\bmod p$.
Multiplying the ratios proves the lemma, including $p=3$.
\end{proof}

At $m=32$ we have $1-2z=0$. Now
$H/(p-1)=(1+p+\dots+p^{r-1})/2\equiv1/2\bmod p$ and this exponent
is integral. Thus $2^H=(1+pq)^{H/(p-1)}\equiv1+pq/2\bmod p^2$.
Combining Lemmas~\ref{central} and \ref{deform} proves the
even-power conclusion at $32$.

\section{Translation to the other two bases}\label{sectrans}
The two remaining arguments of the Legendre polynomial are $3$ and
$-3$. As $H$ is even, it suffices to evaluate $P_H(3)$.
The translation below uses two digits of the upper block.
Retaining only the residue of the central coefficient would miss
the correction.

\begin{lemma}\label{translate}
For every $r=2n\ge2$,
\[
 P_H(3)-A_r\equiv \frac{p^2 q}{2}A_{r-2}\pmod{p^{n+2}} .
\]
\end{lemma}
\begin{proof}
Put $D=D_r=H/2$. By \eqref{legcoef} with $x=1$,
\[
 P_H(3)=\ct t{2H}\big(t(t+1)(t+2)\big)^H.
\]
Expanding $\big((t+1)^3-(t+1)\big)^H$ gives
\begin{equation}\label{shift}
 P_H(3)=A_r+\sum_{i=1}^{D}(-1)^i
            \binom H{D+i}\binom{N-1+2i}{2i}.
\end{equation}
Terms with exponent below $2H$ disappear, and $D$ is even.
For $b=\vp(i)$, the last binomial is
\[
 \frac{N}{2i}\prod_{j=1}^{2i-1}(1+N/j)
\]
and has valuation $r-b$, since $2i<N$. The preceding binomial
has valuation at least $\lceil b/2\rceil$. Indeed the lower $b$
digits of both $D+i$ and $D-i$ agree with those of $D$. For each
odd $j\le b$ the remainder of $D$ modulo $p^j$ is $(3p^j-1)/4$.
These remainders force carries on addition at each such position.
Counting factorial multiples as in Lemma~\ref{deform} gives the bound.
Thus every product has valuation at least $n+1$ and a product
with $b\le r-3$ has valuation at least $n+2$.

Set $M=p^{r-2}$. The retained indices are $i=Ma$ with $1\le a\le D_2$,
since $D=MD_2+D_{r-2}$ and $H=MH_2^*+H_{r-2}^*$. The binomial
$\binom H{D+i}$ has the same valuation and leading unit as
$A_{r-2}\binom{H_2^*}{D_2+a}$. To verify this, the lower $r-2$
digits of the two addends are those of $D_{r-2}$.
There is no carry across the boundary since $2D_{r-2}=H_{r-2}^*<M$,
so valuations add. For a factorial $j!$ with base-$p$ digits $j_\nu$,
its unit after division by $p^{\vp(j!)}$ is
\[
 (-1)^{\vp(j!)}\prod_\nu j_\nu!\pmod p .
\]
This follows by iterating the recursion used in \eqref{facratio}
and $U(j)\equiv(-1)^{\lfloor j/p\rfloor}(j\bmod p)!\bmod p$
by Wilson's theorem. In the binomial quotient the signs and digit
factorials therefore split at the same boundary.

Since $M$ is odd and the last product in \eqref{shift} can be replaced
by $p^2/(2a)$ with relative error in $p\Zp$, the lower bound $n+1$
just proved yields
\begin{equation}\label{shortshift}
 P_H(3)-A_r\equiv A_{r-2} E\pmod{p^{n+2}},\qquad
 E=\frac{p^2}{2}\sum_{a=1}^{D_2}\frac{(-1)^a}{a}\binom{H_2^*}{D_2+a}.
\end{equation}
Lemma~\ref{central} gives $\vp(A_{r-2})=n-1$, including $A_0=1$.
It remains to find $E$ modulo $p^3$.

\smallskip\noindent
\emph{Multiples of $p$.} Write $a=pu$ with $1\le u\le s$.
The lower digits of $D_2\pm pu$ are both $d=3s+2$, with one
carry, and the upper digits are $s+u,s-u$. The leading-unit formula
therefore gives
\[
 \frac{\binom{H_2^*}{D_2+pu}}{A_2}\equiv
 \frac{\binom{2s}{s+u}}{\binom{2s}s}\pmod p.
\]
Comparing coefficients of $x$ in the polynomial identity
$\binom{2s+x}s=\sum_{u=0}^s\binom{2s}{s-u}\binom xu$
gives
\[
 \sum_{u=1}^s\frac{(-1)^u}u\binom{2s}{s+u}
 =-\binom{2s}s(H_{2s}-H_s).
\]
Here the polynomial identity follows by extracting degree $s$
from $(1+t)^{2s}(1+t)^x$ at nonnegative integer $x$.
Consequently the contribution to $E$ is
\[
 -\frac{pA_2}2(H_{2s}-H_s)
 \equiv p^2(1+q/2)\pmod{p^3},
\]
since $H_{2s}=H_h-1/h$, by Lemmas~\ref{harm} and \ref{central}.

\smallskip\noindent
\emph{Units.} Write $a=pu+v$, $1\le v<p$. The low digit of $D_2+a$
must be at most $h$, so $v=s+1+t$ with $0\le t\le h$.
All $0\le u\le s$ then occur. Expanding
$(1+X)^{H_2^*}\equiv(1+X^p)^h(1+X)^h\bmod p$
gives the upper and lower binomials separately. The contribution is
\[
 \frac{p^2}2(-1)^{s+1}
 \sum_{u=0}^s(-1)^u\binom h{s+1+u}
 \sum_{t=0}^h\frac{(-1)^t}{s+1+t}\binom ht
 =\frac{p^2}2(-1)^{s+1}\binom{2s}s\frac{s!\,h!}{d!}
 \pmod{p^3}.
\]
The first sum telescopes by Pascal's rule. The second is the integral
of $x^s(1-x)^h$ from zero to one, evaluated by repeated integration
by parts. Since $d!\,s!\equiv(-1)^s(p-1)!$ and
$(p-1)!\equiv-(h!)^2\bmod p$, the factor after $p^2/2$ reduces to
$(2s)!/h!=1/h\equiv-2\bmod p$. Thus the unit contribution is
$-p^2$ modulo $p^3$.
Adding both contributions gives $E\equiv p^2q/2\bmod p^3$.
This proves the lemma by \eqref{shortshift}. The empty sum over
multiples of $p$ when $p=3$ causes no exception, since
$1+q/2\equiv0\bmod3$ in that case.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{mainblocks}]
By Lemma~\ref{central}, $A_{r-2}\equiv(-p)^{n-1}\pmod{p^n}$.
Using Lemma~\ref{translate} we get
\[
 P_H(3)\equiv(-p)^n(1+pq/2)+(-p)^{n-1}p^2q/2
 =(-p)^n\pmod{p^{n+2}}.
\]
Evenness gives the same value at $-3$, and Lemma~\ref{deform}
completes the two remaining bases. This finishes
Theorem~\ref{mainblocks}.
\end{proof}

\section{Inverse squares and Catalan cubes}\label{sechalf}
The half sums require separate arguments. For the inverse squares
the polynomial in $k$ is exactly the first difference of the
sequence without the weight. For the cubes it is the difference of
two denominator weights at the same index.

\begin{proof}[Proof of Theorem~\ref{maininv}]
Put $u_k=8^k/B_k^2$. Then $u_k/u_{k-1}=2k^2/(2k-1)^2$ for $k\ge1$.
It follows that $(2k^2-4k+1)u_k/k^2=2(u_{k-1}-u_k)$. Thus for every
integer $a\ge0$,
\[
 \sum_{k=1}^a\frac{(2k^2-4k+1)8^k}{k^2B_k^2}
 =2-\frac{2\cdot8^a}{B_a^2}.
\]
At $a=h$ we have, by Lemma~\ref{harm},
\[
 B_h^2=\prod_{j=1}^h(1-p/j)^2
 \equiv1-2pH_h\equiv1+4pq\pmod{p^2}.
\]
Euler's criterion gives $2^h\equiv\eps\bmod p$. Since its square is
$1+pq$, we have $2^h\equiv\eps(1+pq/2)\bmod p^2$, and cubing gives
$8^h\equiv\eps(1+3pq/2)\bmod p^2$. Taking the quotient now proves
Theorem~\ref{maininv}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{maincat}]
For $p\equiv1\bmod3$, the first two evaluations in
\cite[Theorem~4.3, p.~28]{zhsun} apply to this prime and write
$p=x^2+3y^2$. With the same $x,y$ in both evaluations they give
\begin{align*}
 \sum_{k=0}^h\frac{B_k^3}{16^k(k+1)^2}
 &\equiv 2p-24y^2\pmod {p^2},\\
 \sum_{k=0}^h\frac{B_k^3}{16^k(k+1)^3}
 &\equiv 2-24y^2\pmod {p^2}.
\end{align*}
All denominators are units, and the difference of the summands
is $kC_k^3/16^k$. Subtraction proves Corollary~\ref{maincat}.
\end{proof}

The stronger expression in \cite[Corollary~3.1, p.~8]{liu} is
$2p-2+2p^2/y^2$ modulo $p^3$ for the same representation.
This extra digit is independent of the reflection and block
arguments. In particular the two evaluations modulo $p^2$ suffice
for the original question.

\section{Examples and scope}
At $p=3$, direct summation yields
\[
 S_3(-16)=57/64,\qquad S_3(8)=33/16,\qquad
 S_3(-16)+S_3(8)=27\cdot7/64 .
\]
Thus the exponent three in Theorem~\ref{mainref} cannot be raised
uniformly. At $p=5$ the polynomial $P(X)$ is $1+4X+X^2$, and
$P(-1)+P(2)=1$ in $\mathbb F_5$. Hence even the first digit of the
reflection claim fails upon removing the residue condition.

For the translation at $p=7$ and $n=1$, $H=24$,
$A_2=\binom{24}{12}\equiv287\bmod343$ and $q=9$.
The term $p^2q/2\equiv49\bmod343$ brings the result to $336=-7\bmod343$.
At $p=3$ the same check gives $A_2=6$ and correction $18\bmod27$.
In particular a negative sign for the translation would fail in
both examples. Finally $S_1(m)=1$ gives valuation zero, exactly
$\lceil\vp(1)/2\rceil$. This rules out a strict inequality in any
transcription of part (iii). The three bases work because their
arguments in Lemma~\ref{legpoly} are roots and the even-power
translations reduce to $0,3,-3$. The argument does not classify all
bases with the same block estimates.

\section{Code and reproducibility}

The code, exact-arithmetic output records and computational certificates
for this manuscript are deposited in the common reproducibility archive
\cite{zenodoR5}, DOI
\href{https://doi.org/10.5281/zenodo.25674100}{10.5281/zenodo.25674100}.
The archive's \path{PAPER_INDEX.csv} identifies the scripts and their
matching recorded outputs for this paper. The files are located in \path{Reproducibility/R2/code}.
The root \path{README.md} and the README in each calculation directory
give replay instructions, required software, the role of the finite
checks and the optional CUDA configuration. The archive distinguishes
calculations used in proofs from numerical diagnostics and retained
historical tests. The SHA-256 manifest identifies the exact deposited
files. Finite prime sweeps are not substitutes for arguments valid at
all primes.

The proofs are finite and algebraic. For independent numerical
checks, the accompanying Python files use only the standard
library. With Python 3.12.16 and assertions enabled, run
\begin{verbatim}
python3 check_sun82extra.py
python3 -c "from check_early81 import blocks; blocks()"
\end{verbatim}
The first command verifies \eqref{finiteid} by exact rational arithmetic
for $0\le n\le250$. It evaluates the two logarithm identities and
Theorem~\ref{maininv} for all 167 odd primes through 1000.
At the eligible 87 and 80 primes it checks Theorem~\ref{mainref}
and Corollary~\ref{maincat}, respectively, including Liu's extra digit.
It also checks the two corrections separately in ten pairs $(p,n)$
using $P_H(3)=\sum_{j=0}^H\binom Hj\binom{H+j}j$ from \eqref{legeq}.
The second command accumulates the exact binomial recurrence with
modular powers of each base, testing the valuation at every length
up to $6561,2401,121,361,529,961$ at $p=3,7,11,19,23,31$ respectively,
and testing the prescribed residue at each even power reached.
These deterministic CPU checks use integer or rational arithmetic.
No finite range is used to infer a universal statement.

\section{Provenance statement}
ChatGPT and Codex assisted with the mathematical derivations, the
comparison with prior work, the writing of this manuscript and the
exact computational checks. This draft awaits human verification
of the arguments and attribution. No formal proof verification is claimed.


\begin{thebibliography}{99}
\bibitem{sun19}
Z.-W. Sun, \emph{Open conjectures on congruences},
Nanjing Univ. J. Math. Biquarterly \textbf{36} (2019), no.~1, 1--99.
\href{https://doi.org/10.3969/j.issn.0469-5097.2019.01.01}{doi:10.3969/j.issn.0469-5097.2019.01.01}. \href{https://www.researchgate.net/profile/Zhi-Wei-Sun/publication/336577970_Open_Conjectures_on_Congruences/links/5da8771092851caa1babda58/Open-Conjectures-on-Congruences.pdf\#page=13}{Author copy, p.~13}.
\bibitem{sun11}
Z.-W. Sun, \emph{On congruences related to central binomial coefficients},
J. Number Theory \textbf{131} (2011), 2219--2238.
\href{https://arxiv.org/abs/0911.2415}{arXiv:0911.2415}.
\bibitem{blocks}
S. Pineda Montoya, \emph{Supercongruences for factorial blocks at complex multiplication parameters},
\href{https://hexagonmath.org/pdf/2612.00907v1}{HexagonMath 2612.00907v1}.
\bibitem{zhsun}
Z.-H. Sun, \emph{Congruences concerning binomial coefficients and binary quadratic forms},
\href{https://arxiv.org/abs/2210.17255v4}{arXiv:2210.17255v4} (2022).
\bibitem{liu}
Y. Liu, \emph{Finite-sum identities and supercongruences for cubes of Catalan numbers},
\href{https://borowiecki.dev/pdf/2610.34160}{preprint, Corollary 3.1}.
\bibitem{zenodoR5}
S. Pineda Montoya and V. Men{\dj}u\v{s}i\'c,
\emph{Supercongruences: code and reproducibility for fourteen research manuscripts},
Zenodo (2026), version R5.
\href{https://doi.org/10.5281/zenodo.25674100}{doi:10.5281/zenodo.25674100}.
\end{thebibliography}
\end{document}